\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Bohm's quantum potential on an embedded hypersurface: one Jacobian, three consequences, and why a fold is not a node},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Bohm's quantum potential on an embedded hypersurface: one
Jacobian, three consequences, and why a fold is not a node}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
Bohm's quantum potential
\(Q = -\tfrac{\hbar^2}{2m}\Delta\sqrt\rho/\sqrt\rho\) is usually read
off Schrödinger's equation. It also arises without one, as the Jacobian
of the change of variables from particle positions to their density, the
collective-field term \(\tfrac{\hbar^2}{8m}\mathcal I[\rho]\), with
\(\mathcal I[\rho] = \int|\nabla\rho|^2/\rho\) the Fisher information.
We collect four facts that follow from that single term. It is
Madelung's quantum pressure. It is the rate at which heat flow raises
the density's Shannon entropy (de Bruijn's identity). Through the
Cramér--Rao bound it gives \(\Delta x\,\Delta p \ge \hbar/2\) (Stam).
And on the three-sphere it is the Einstein--Hilbert action of the
conformal metric \(\rho^2\gamma\) less \(3\int\rho\), which holds only
in three dimensions, with the sharp logarithmic Sobolev bound
\(\int\rho\ln\rho \le \mathcal I/6\). We then put \(Q\) on an embedded
hypersurface, where it is a property of the induced metric. The identity
\(\int\rho Q = \tfrac{\hbar^2}{8m}\mathcal I\) holds on a
finite-amplitude graph over the three-sphere. On a slice foliated by
shifted round spheres, a density uniform on every shell still has an
angular quantum potential,
\(-\hbar^2/mr^2 + (3\hbar^2/2m)(w/r)z + O(w^2)\). It is set by the
shells' dipole \(E'/E = -wz\), which is a Doppler dipole. A fold of a
projection turns a smooth density into \(f(0)/\sqrt y\), whose flat
quantum potential \(-5\hbar^2/32my^2\) diverges like a node's. In the
hypersurface's own metric the same density is smooth and \(Q\) is
finite, zero for a locally uniform input: a fold is not a node. On the
round sphere a density dent of degree \(n - 1\) produces
\(\delta Q = \hbar^2(n^2 - 1)\delta\rho/4m\rho_0a^2\). It rides on the
conformal first variation of the embedding, with no transverse-traceless
deformation.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322829}{10.5281/zenodo.24322829},
with its verification scripts (tests 324 and 610) and run log. Appendix
V indexes every displayed result against the check that verifies it and
discloses the use of AI systems. The author's other work is archived at
concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} Bohm (1952) wrote Schrödinger's equation in
polar form and read the extra term as a quantum potential. Madelung
(1927) had read the same term as the pressure of a quantum fluid. That
the term is the Fisher information of the density, over 8, underlies
derivations of quantum mechanics from minimum Fisher information
(Reginatto 1998) and from an exact uncertainty principle (Hall and
Reginatto 2002). The collective-field method produces the same term as a
Jacobian (Jevicki and Sakita 1980). De Bruijn's identity, which says
heat flow raises entropy at the Fisher rate, and the Cramér--Rao route
to Heisenberg's inequality are both in Stam (1959). In Bohmian mechanics
the distribution \(\rho = |\psi|^2\) is postulated as quantum
equilibrium (Dürr, Goldstein and Zanghì 1992) or reached by relaxation
(Valentini 1991).

\textbf{What is new.} Two things.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  One term, five readings, assembled from one origin (Section 2):
\end{enumerate}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
reading
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
of the term \(\tfrac{\hbar^2}{8m}\int|\nabla\rho|^2/\rho\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
collective field & the Jacobian of nodes \(\to\) density \\
Bohm, Madelung & \(\int\rho Q\), the quantum pressure's energy \\
information & the rate at which heat flow raises the Shannon entropy \\
uncertainty & with Cramér--Rao, \(\Delta x\,\Delta p \ge \hbar/2\) \\
geometry & on \(S^3\), the Einstein--Hilbert excess of the conformal
metric \(\rho^2\gamma\) \\
\end{longtable}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{1}
\tightlist
\item
  \(Q\) on embedded hypersurfaces, where it belongs to the induced
  metric (Sections 3--6): the identity at finite amplitude, the angular
  \(Q\) of shells and its Doppler dipole, the fold that is not a node,
  and the dent channel.
\end{enumerate}

The same Jacobian is the node-to-lift map of the level sets of flat
four-space {[}S5{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{one-term}{%
\subsection{2. One term}\label{one-term}}

\textbf{Proposition 2.1 (the Jacobian; from {[}S5{]}).} \emph{For
\(\psi = \sqrt\rho\,e^{iS}\),
\(|\nabla\psi|^2 = \rho|\nabla S|^2 + |\nabla\rho|^2/4\rho\) pointwise.
On a closed Riemannian manifold, with no boundary term,
\(\int\rho Q\,dV = \tfrac{\hbar^2}{8m}\int|\nabla\rho|^2/\rho\,dV\). The
second term is the Jevicki--Sakita Jacobian of the change from particle
coordinates to density.}

\textbf{Proposition 2.2 (de Bruijn).} \emph{Under the heat flow
\(\partial_t\rho = \Delta\rho\) on a closed manifold, the Shannon
entropy \(H = -\int\rho\ln\rho\) rises at exactly the Fisher rate,
\(dH/dt = \mathcal I[\rho]\).}

\emph{Proof.}
\(dH/dt = -\int(\Delta\rho)(\ln\rho + 1)\,dV = \int\nabla\rho\cdot\nabla\ln\rho\,dV = \int|\nabla\rho|^2/\rho\,dV\),
with no boundary term on a closed manifold. \(\square\) \emph{(test 610
P1: on \(S^3\), for \(\rho_0 \propto 1 + 0.5U_1 + 0.3U_2 + 0.2U_3\), at
\(t = 0.05\) and \(0.2\), within the registered \(10^{-8}\))}

\textbf{Proposition 2.3 (Stam's Heisenberg).} \emph{For
\(\psi = \sqrt\rho\,e^{iS}\) on the line, \(\int\rho\,dx = 1\), with
\(\mathcal I = \int\rho'^2/\rho\,dx\) the Fisher information,}
\[\mathrm{Var}(p) = \frac{\hbar^2\mathcal I}4 + \hbar^2\,\mathrm{Var}_\rho(S'). \tag{2.1}\]
\emph{Cramér--Rao, \(\mathcal I\,\mathrm{Var}(x) \ge 1\), then gives
\(\Delta x\,\Delta p \ge \hbar/2\), with equality exactly for a Gaussian
amplitude with affine phase.}

\emph{Proof.}
\(\hat p\psi = -i\hbar\big((\sqrt\rho)' + i\sqrt\rho\,S'\big)e^{iS}\),
so
\(\langle p^2\rangle = \hbar^2\int\big((\sqrt\rho)'^2 + \rho S'^2\big) = \hbar^2\mathcal I/4 + \hbar^2\int\rho S'^2\)
and \(\langle p\rangle = \hbar\int\rho S'\). Equality in Cramér--Rao
holds only for a Gaussian \(\rho\), and \(\mathrm{Var}_\rho(S') = 0\)
only for constant \(S'\). \(\square\) \emph{(P2: Gaussian \(0.5\) to
\(10^{-12}\); a two-bump mixture \(0.952\); \(\mathrm{sech}^2\),
\(\pi/6 = 0.5236\))}

\textbf{Proposition 2.4 (the geometric reading).} \emph{Let \(\rho > 0\)
be a conformal factor on the unit \(S^3\) and
\(W_2(g) = \tfrac12\int R(g)\,dV_g\) the Einstein--Hilbert action. Then}
\[W_2(\rho^2\gamma) = 3\int_{S^3}\rho\,dV_\gamma + \mathcal I[\rho], \tag{2.2}\]
\emph{and the first variation of \(W_2 - 3\int\rho\) in \(\rho\) is
\(-4\Delta\sqrt\rho/\sqrt\rho = \tfrac{8m}{\hbar^2}Q\). If
\(\int\rho\,dV_\gamma = 2\pi^2\), the sharp logarithmic Sobolev
inequality of the unit \(S^3\) gives
\(\int\rho\ln\rho\,dV_\gamma \le \tfrac16\mathcal I[\rho] = \tfrac16\big(W_2(\rho^2\gamma) - 6\pi^2\big)\).}

\emph{Proof.} With \(\rho = e^\zeta\),
\(R(e^{2\zeta}\gamma) = e^{-2\zeta}(6 - 4\Delta\zeta - 2|\nabla\zeta|^2)\)
and \(dV_g = e^{3\zeta}dV_\gamma\), so
\(R\,dV_g = \rho(6 - 4\Delta\zeta - 2|\nabla\zeta|^2)\,dV_\gamma\).
Integrating \(-4\rho\Delta\zeta\) by parts gives
\(+4\rho|\nabla\zeta|^2\), and
\(\rho|\nabla\zeta|^2 = |\nabla\rho|^2/\rho\). In dimension \(n\) the
weight is \(\rho^{n-2}\), linear only for \(n = 3\). The variation of
\(\mathcal I\) is
\(-2\Delta\rho/\rho + |\nabla\rho|^2/\rho^2 = -4\Delta\sqrt\rho/\sqrt\rho\).
The logarithmic Sobolev inequality on the unit \(S^3\) with normalised
measure is \(\mathrm{Ent}(f^2) \le \tfrac23\int|\nabla f|^2\) (Mueller
and Weissler 1982; Beckner 1993); put \(f^2 = \rho\). \(\square\)
\emph{(P7)}

So the quantum pressure (dynamics), the entropy production of smoothing
(information), the uncertainty bound (kinematics) and, on the
three-sphere, the scalar curvature of a conformal metric (geometry) are
one term. Read as the Jacobian of a change of variables, that term needs
no postulate.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{on-an-embedded-hypersurface}{%
\subsection{3. On an embedded
hypersurface}\label{on-an-embedded-hypersurface}}

On a hypersurface with induced metric \(g\),
\(Q_g = -\tfrac{\hbar^2}{2m}\Delta_g\sqrt\rho/\sqrt\rho\), with \(\rho\)
a density with respect to \(dV_g\). The embedding enters only through
\(g\), but it enters fully.

\textbf{Proposition 3.1 (the identity at finite amplitude).} \emph{On
the radial graph \(r = 1 + 0.3\cos2\chi\) over \(S^3\), with its full
induced metric \((r^2 + r'^2)\,d\chi^2 + r^2\sin^2\chi\,d\Omega^2\), and
\(\rho \propto 1 + 0.4\cos\chi + 0.2\cos3\chi\),
\(\int\rho Q_g\,dV_g = \tfrac{\hbar^2}{8m}\int|\nabla\rho|_g^2/\rho\,dV_g = 0.428623982404\)
(\(\hbar = m = 1\)).} \emph{(P3)}

This is integration by parts on a closed manifold, and it needs no
small-amplitude expansion. A density uniform with respect to \(dV_g\)
has \(Q_g = 0\) on every hypersurface.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{shells-and-their-doppler-dipole}{%
\subsection{4. Shells and their Doppler
dipole}\label{shells-and-their-doppler-dipole}}

A quasi-spherical Szekeres slice is foliated by round two-spheres whose
centres drift from one to the next (Szekeres 1975; Hellaby and Krasiński
2002). Its metric is
\[g = \frac{H^2}{1 - k}\,dr^2 + \frac{\Phi^2}{E^2}(dp^2 + dq^2), \qquad H = \Phi' - \Phi\frac{E'}E, \qquad
E = \frac S2\Big[\Big(\frac{p - P_s}S\Big)^2 + \Big(\frac{q - Q_s}S\Big)^2 + 1\Big],\]
with Szekeres's centre functions written \(P_s, Q_s\) to keep \(Q\) for
the quantum potential. The function \(E\) is the Doppler factor of a
boosted observer in the light-cone model of the shells, and \(E'/E\) is
the Doppler dipole of the boost from one shell to the next (companion
note on Szekeres shells).

\textbf{Proposition 4.1.} \emph{Take \(k = 0\), \(\Phi = r\),
\(P_s = Q_s = 0\), \(S = e^{wr}\), and the shell-uniform amplitude
\(\sqrt\rho = r\). With the Laplace--Beltrami operator of \(g\),}
\[Q = -\frac{\hbar^2}{m r^2} + \frac{3\hbar^2}{2m}\,\frac wr\,z + O(w^2), \qquad \frac{E'}E = -wz + O(w^2),\]
\emph{with \(z = (p^2 + q^2 - 1)/(p^2 + q^2 + 1)\), the stereographic
height on each shell, held fixed in \(r\).} \emph{(P4)}

At \(k = 0\) the slice is flat \(\mathbb R^3\) in non-concentric
spherical coordinates ({[}MA{]}, Corollary 7.5(1)); the choice isolates
the drift of the shells. In Cartesian terms
\(|X - \tfrac12wr^2\hat e_3| = r + O(w^2)\) gives
\(r(X) = |X| - \tfrac12w|X|X_3 + O(w^2)\), and
\(\Delta r = 2/r - 3wz + O(w^2)\), the same angular term. With \(k > 0\)
the shells also bend into the fourth coordinate, by the same mechanism.
The \(O(w^2)\) in \(E'/E\) comes from holding \(z\) fixed: against the
moving direction cosine \(n_3(r) = 1 - S/E\), \(E'/E = -w\,n_3(r)\)
exactly.

Each shell is intrinsically round, so its own spectrum cannot see the
drift. A density uniform on every shell has no angular structure on any
one of them, yet its quantum potential is angular, because the radial
derivative crosses tilted shells. The angular part is exactly the
shells' Doppler dipole.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{a-fold-is-not-a-node}{%
\subsection{5. A fold is not a node}\label{a-fold-is-not-a-node}}

A nodal line of \(\psi\) makes \(Q\) diverge as the inverse square of
the distance to it: \(|\psi| \propto r\) gives \(Q = -\hbar^2/2mr^2\).
So does a fold of a projection: an observation that is not injective,
such as the Gauss map of a hypersurface past its first fold.

\textbf{Proposition 5.1.} \emph{Push a smooth density \(f(x)\,dx\)
(\(f(0) > 0\)) on \(\mathbb R\) through the two-to-one fold
\(y = x^2 \ge 0\). Summing the two branches, the image density with
respect to \(dy\) is
\(\big(f(\sqrt y) + f(-\sqrt y)\big)/2\sqrt y = f(0)/\sqrt y + O(\sqrt y)\),
and its flat quantum potential is}
\[Q_{\rm flat} = -\frac{5\hbar^2}{32\,m\,y^2}.\] \emph{With the metric
induced on the branch, \(dx^2 = dy^2/4y\), the density with respect to
\(dV_g\) is \(f(\sqrt y) + f(-\sqrt y)\), a smooth function of \(y\) (an
even smooth function of \(x\) is a smooth function of \(x^2\)), positive
at the fold. So \(Q_g\) is finite there, and for a locally uniform input
the density is the constant \(2f(0)\) and \(Q_g = 0\).} \emph{(P5)}

So the divergence belongs to the projection, not to the object. The
quantum potential has to be computed in the hypersurface's own metric.
What a fold does lose is the label of the branch, which is a quantity of
information. \texttt{test\_324} P4--P5 (this paper's bundle) computes it
as a conditional entropy on a folded family of hypersurfaces.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-dent-channel}{%
\subsection{6. The dent channel}\label{the-dent-channel}}

\textbf{Proposition 6.1.} \emph{On the round sphere of radius \(a\), for
\(\rho = \rho_0(1 + \epsilon\,U_{n-1}(\cos\chi))\), a dent of degree
\(n - 1\), the first-order quantum potential is}
\[\delta Q = \frac{\hbar^2(n^2 - 1)}{4m\rho_0a^2}\,\delta\rho. \tag{6.1}\]
\emph{(P6, \(n = 2, \ldots, 6\))}

With the closed-universe Poisson equation of {[}S5{]},
\(\delta\rho_n = (n^2 - 4)\zeta_n/4\pi Ga^2\), a potential dent
\(\zeta_n\) drives the quantum potential through \((n^2 - 1)(n^2 - 4)\).
The deformation behind it is the radial graph \(r = a(1 + \zeta)\),
whose induced metric is
\(a^2[(1 + \zeta)^2\gamma + d\zeta\otimes d\zeta]\), with first
variation \(2\zeta\gamma\), pure trace. Because the background amplitude
\(\sqrt{\rho_0}\) is constant, \((\delta\Delta_g)\sqrt{\rho_0} = 0\), so
this metric variation leaves (6.1) unchanged at first order. That
direction is admitted by the embedding at first order ({[}MA{]}, Theorem
E). The transverse-traceless directions, which the embedding obstructs,
are not needed for any density or quantum-potential response.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{7. Summary}\label{summary}}

The quantum potential is one term with four readings: a collective-field
Jacobian, Madelung's pressure, the entropy production of smoothing, and,
with Cramér--Rao, the uncertainty bound. On an embedded hypersurface it
belongs to the induced metric. The identity
\(\int\rho Q = \tfrac{\hbar^2}{8m}\mathcal I\) holds at finite
amplitude. A shell-uniform density on a drifting family of round shells
carries the angular quantum potential of the shells' Doppler dipole. A
fold of a projection mimics a node in flat coordinates and is regular in
the hypersurface's own. Density dents reach the quantum potential
through the conformal variation of the embedding alone.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_610\_quantum\_potential.py} (Python 3,
sympy, numpy, scipy), 7 checks, all pass. The bundle also holds
\texttt{test\_324\_atlas\_worked\_connections.py} (8 checks), which the
table cites, all passing. Its docstring registers each check before the
run. The run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
result & check \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & cited: {[}S5{]} (its test 609 P5) \\
Proposition 2.2 & P1 \\
Proposition 2.3 & P2 (real amplitudes); (2.1) proved in the text \\
Proposition 2.4 & P7 (symbolic; quadrature) \\
Proposition 3.1 & P3 \\
Proposition 4.1 & P4 (exact) \\
Proposition 5.1 & P5 (exact) \\
Proposition 6.1 & P6 (exact) \\
§5's branch entropy & \texttt{test\_324} P4--P5 (this paper's bundle) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\item
  W. Beckner, \emph{Sharp Sobolev inequalities on the sphere and the
  Moser--Trudinger inequality}, Ann. of Math. 138 (1993) 213--242.
\item
  D. Bohm, \emph{A suggested interpretation of the quantum theory in
  terms of ``hidden'' variables. I}, Phys. Rev.~85 (1952) 166--179.
\item
  D. Dürr, S. Goldstein and N. Zanghì, \emph{Quantum equilibrium and the
  origin of absolute uncertainty}, J. Stat. Phys. 67

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1991}
  \tightlist
  \item
    843--907.
  \end{enumerate}
\item
  M. J. W. Hall and M. Reginatto, \emph{Schrödinger equation from an
  exact uncertainty principle}, J. Phys. A 35 (2002) 3289--3303.
\item
  C. Hellaby and A. Krasiński, \emph{You can't get through Szekeres
  wormholes: or, regularity, topology, and causality in quasispherical
  Szekeres models}, Phys. Rev.~D 66 (2002) 084011, arXiv:gr-qc/0206052.
\item
  A. Jevicki and B. Sakita, \emph{The quantum collective field method
  and its application to the planar limit}, Nucl. Phys. B 165 (1980)
  511--527.
\item
  E. Madelung, \emph{Quantentheorie in hydrodynamischer Form}, Z. Phys.
  40 (1927) 322--326.
\item
  C. E. Mueller and F. B. Weissler, \emph{Hypercontractivity for the
  heat semigroup for ultraspherical polynomials and on the n-sphere}, J.
  Funct. Anal. 48 (1982) 252--283.
\item
  M. Reginatto, \emph{Derivation of the equations of nonrelativistic
  quantum mechanics using the principle of minimum Fisher information},
  Phys. Rev.~A 58 (1998) 1775--1778; Erratum, Phys. Rev.~A 60 (1999)
  1730.
\item
  A. J. Stam, \emph{Some inequalities satisfied by the quantities of
  information of Fisher and Shannon}, Inform. Control 2

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1958}
  \tightlist
  \item
    101--112.
  \end{enumerate}
\item
  P. Szekeres, \emph{A class of inhomogeneous cosmological models},
  Commun. Math. Phys. 41 (1975) 55--64.
\item
  A. Valentini, \emph{Signal-locality, uncertainty, and the subquantum
  H-theorem. I}, Phys. Lett. A 156 (1991) 5--11.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}S5{]} \emph{Nodes, density and potential on a closed three-sphere:
  the Poisson equation of a closed universe as a collective field}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322827}{10.5281/zenodo.24322827}.
\item
  {[}MA{]} \emph{Riemannian three-manifolds as hypersurfaces of
  Euclidean four-space: the realizability operator, its symbol, and its
  linearisation at the round sphere}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}.
\end{itemize}

\end{document}